\documentclass[11pt]{article}
\usepackage[a4paper,margin=2.5cm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=black]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}

\newcommand{\OPT}{\mathrm{OPT}}
\newcommand{\TEL}{\mathrm{TEL}}
\newcommand{\Rdet}{R_{\mathrm{det}}}

\title{Online KV-Cache Scheduling at Fixed Memory:\\A Competitive Ratio of Order the Square Root of $n$}
\author{Sebastian Senge, Independent Researcher}
\date{}

\begin{document}
\maketitle

\begin{abstract}
A language-model server keeps a cache for every running request, and the cache grows by one unit per output token. The scheduler decides when each request starts so that the total cache stays within a memory $M$, and the objective is the total latency. We determine the order of the deterministic competitive ratio $\Rdet(n,M)$ for a fixed memory $M$ as a function of the number $n$ of requests: it is $\Theta_M(\sqrt n)$ for every fixed $M\ge6$, and $O_M(\sqrt n)$ for every fixed $M\ge2$ with one policy for all $n$. For $M=4$ the ratio is at most $36$, for $M=3$ at most $2$, and for $M=2$ exactly $1$. The case $M=5$ is open. The lower bound uses two streams of requests with opposite preferences and a burst, and the upper bound combines a fluid relaxation over cycles of the schedule graph with a policy that runs a tight cycle in chunks. Finite claims are checked by exact computation, and exhaustive search on small instances gives lower bounds such as $16/9$ for $M=6$ and $n=3$.
\end{abstract}

\section{Model and results}

Fix an integer memory $M\ge2$ (for $M=1$ no request fits, since $s+o\ge2$). A request is a triple $(a,s,o)$: arrival $a\in\mathbb Z_{\ge0}$, prompt length $s\ge1$, output length $o\ge1$, with $s+o\le M$. It is revealed at time $a$. If it starts in round $b\ge a$, it is active in rounds $b,\dots,b+o-1$, uses $s+(t-b)+1$ units of memory in active round $t$, and completes at $C=b+o$. In every round the total memory of the active requests is at most $M$. A started request cannot be paused, restarted or rejected. The cost is $\TEL=\sum(C-a)$, the total end-to-end latency. A deterministic scheduler is causal: its decisions in round $t$ depend only on requests with arrival at most $t$. $\OPT$ is the minimum cost with full knowledge of the instance. As in \cite{D26},
\[
\Rdet(n,M)=\inf_{A}\ \sup_{|I|=n}\ \TEL(I;A)/\OPT(I).
\]

\paragraph{Previous best bounds.} The model is that of \cite{D26}. There the supremum over $M$ of the ratio is determined up to a constant factor (between $(n-1)/12$ and $n$), and at a fixed $M$ the upper bound $n$ is given, with a memory that grows with $n$; the quantity studied here is different: $\Rdet(n,M)$ at a fixed memory $M$ as a function of $n$. The lower bound of order $\sqrt n$ of \cite{J25} also uses a memory that grows with $n$ ($n=M/2+1$), and shows that no constant ratio is possible in the fully online model. To our knowledge the fixed-memory dependence is not determined in \cite{D26} or \cite{J25}, and the statements below are not implied by them.

\begin{theorem}\label{thm:1}
For every fixed $M\ge6$, $\Rdet(n,M)=\Theta_M(\sqrt n)$. The upper bound $O_M(\sqrt n)$ holds for every fixed $M\ge2$, with one policy for all $n$.
\end{theorem}

\begin{theorem}\label{thm:2}
$\Rdet(n,M)\le36$ for $M=4$, $\Rdet(n,3)\le2$ and $\Rdet(n,2)=1$, for all $n$.
\end{theorem}

The case $M=5$ is open: Theorem~\ref{thm:1} gives $O(\sqrt n)$, and whether the ratio is bounded is not decided. The constants are not optimized. The scripts described in Section~\ref{sec:sim} check the finite claims (workload inequalities, explicit $\OPT$ schedules, the small-$n$ table); the general proofs rest on the text.

\paragraph{Conventions.} A \emph{type} is a pair $(s,o)$; we write $(s,o)[s+1..s+o]$ to show its memory per round. The \emph{load} of a round is its total memory use. $N(r)$ is the number of requests with arrival at most $r$ and $C>r$, so $\TEL=\sum_rN(r)$. A set of requests \emph{fits in a window of $L$ rounds} if it has a feasible schedule that uses only these $L$ rounds. Deleting requests from a feasible schedule keeps it feasible.

\section{Lower bound for $M\ge6$}

\subsection{Gadgets}

Each gadget has two burst types $P$ and $Q$ and two periodic streams. Stream $S_Q$ keeps the scheduler busy while type $P$ can run beside it at no extra time ($P$ \emph{rides}) and $Q$ is blocked. Stream $S_P$ does the same with the roles exchanged. $T$ is a multiple of $3$ and $m=\lfloor M/5\rfloor$.

\begin{center}
\small
\begin{tabular}{@{}cp{1.5cm}p{1.6cm}p{1.6cm}p{3.3cm}p{3.3cm}@{}}
\toprule
$M$ & $P$ & $Q$ & burst & $S_Q$ (blocks $Q$) & $S_P$ (blocks $P$)\\
\midrule
$6$ & $(3,1)[4]$ & $(1,2)[2,3]$ & $T$ $P$, $T$ $Q$ & $(1,2)$ at round 0, $(2,4)[3..6]$ at round 1; period 5 & $(2,2)[3,4]$; period 2\\
$7$ & $(1,2)[2,3]$ & $(4,1)[5]$ & $T$ $P$, $T$ $Q$ & $(2,5)[3..7]$; period 5 & $(1,2)$: one at round 0, two at round 1; period 3\\
$8$ & $(1,3)[2,3,4]$ & $(5,1)[6]$ & $2T/3$ $P$, $T$ $Q$ & $(2,4)[3..6]$; period 4 & $(1,3)$: one at rounds 0 and 1, two at round 3; period 6\\
$\ge9$ & $(4,1)[5]$ & $(1,3)[2,3,4]$ & $mT$ $P$, $T$ $Q$ & $(M{-}6,6)[M{-}5..M]$; period 6 & $(M{-}5,1)[M{-}4]$; period 1\\
\bottomrule
\end{tabular}
\end{center}

The burst has at most $MT$ requests, and every stream releases at most one request per round on average.

\begin{lemma}[either type alone is fast]\label{lem:1}
Each half of the burst fits in a window of $T+2$ rounds.
\end{lemma}
\begin{proof}
The one-round types run one per round, and for $M\ge9$, $m$ per round ($5m\le M$). For $M=6,7$ start one $(1,2)$ per round: the load is at most $2+3=5$. For $M=8$ start $(1,3)$ in the first two rounds of every three: the loads are at most $6,5,7$. For $M\ge9$ start one $(1,3)$ per round: the load is at most $9$.
\end{proof}

\begin{lemma}[riding]\label{lem:2}
Run the stream requests on arrival. Beside $S_Q$ one $P$ fits in every period. Beside $S_P$ one $Q$ fits in every period, except for $M\ge9$, where one $Q$ fits in every three periods. So one burst request of the riding type fits in every $6$ rounds.
\end{lemma}
\begin{proof}
Loads including the rider, with rounds of a period counted from $0$.
$M=6$, $S_Q$: $P$ in round $0$; loads $2{+}4$, $3{+}3$, $4$, $5$, $6$.
$M=6$, $S_P$: $Q$ starts in round $1$; loads $4{+}2$ in round $1$ and $3{+}3$ in the next round $0$.
$M=7$, $S_Q$: $P$ starts in round $0$; loads $3{+}2$, $4{+}3$, $5$, $6$, $7$.
$M=7$, $S_P$: $Q$ in round $0$; loads $2{+}5$, $3{+}2\cdot2$, $2\cdot3$.
$M=8$, $S_Q$: $P$ starts in round $3$; loads $6{+}2$, then $3{+}3$ and $4{+}4$ in the next period, then $5$.
$M=8$, $S_P$: $Q$ in round $0$; loads $2{+}6$, $3{+}2$, $4{+}3$, $4{+}2\cdot2$, $2\cdot3$, $2\cdot4$.
$M\ge9$, $S_Q$: $P$ in round $0$; load $(M-5)+5$, then at most $M$.
$M\ge9$, $S_P$: one $Q$ at a time; load at most $(M-4)+4$.
\end{proof}

\subsection{Two workload lemmas}

\begin{lemma}[blocking]\label{lem:3}
If a set of requests of the types listed fits in a window of $L$ rounds, then
\begin{center}
\begin{tabular}{@{}clc@{}}
\toprule
$M$ & types of $S_Q$ and $Q$ & types of $S_P$ and $P$\\
\midrule
$6$ & $\#(1,2)+4\#(2,4)\le L$ & $2\#(2,2)+\#(3,1)\le L$\\
$7$ & $5\#(2,5)+\#(4,1)\le L$ & $\#(1,2)\le L$\\
$8$ & $4\#(2,4)+\#(5,1)\le L$ & $\tfrac32\#(1,3)\le L$\\
$\ge9$ & $6\#(M{-}6,6)+\#(1,3)/M\le L$ & $\#(M{-}5,1)+\#(4,1)/M\le L$\\
\bottomrule
\end{tabular}
\end{center}
In the last row the two counts of the $S_P$ column refer to the origin of a request: $\#(M{-}5,1)$ counts stream requests and $\#(4,1)$ counts burst requests. This matters only for $M=9$, where both have type $(4,1)$. In each case the weight released by the stream in one period equals the length of the period.
\end{lemma}
\begin{proof}
Let $k_t$ be the number of requests of the multi-round type under discussion that start in round $t$.

\emph{$M=6$, $S_Q$.} Write $X=(1,2)$, $R=(2,4)$. Two $R$ never overlap: in the final round of the older one the load would be at least $6+3$. For $X$ we have $2k_t+3k_{t-1}\le6$, so $k_t\le2$ (three would give load $9$ one round later), and $k_t=2$ forces $k_{t-1}=k_{t+1}=0$. $X$ can meet $R$ only in the second round of $X$ and the first round of $R$: if the first round of $X$ lies in round $i\le3$ of $R$, the next round has load at least $(3+i)+3\ge7$, and round $4$ of $R$ is full. If two $X$ start together, neither meets $R$, since $3+3+3>6$. Charge a single $X$ to its first round, and a pair to its two rounds. The charged rounds contain no $R$. They are distinct, because the second round of a pair has no starts. So $\#X+4\#R\le L$.

\emph{$M=6$, $S_P$.} Two $(2,2)$ never overlap (offset $1$ gives $4+3$, offset $0$ gives $8$ in the second round). $(3,1)$ needs $4$ and meets neither another $(3,1)$ nor a $(2,2)$.

\emph{$M=7$, $S_Q$.} The last round of $(2,5)$ is full, so two of them never overlap. $(4,1)$ needs $5$ and meets neither another $(4,1)$ nor a $(2,5)$, whose load is at least $3$.

\emph{$M=7$, $S_P$.} $2k_t+3k_{t-1}\le7$ gives $k_t\le2$, and $k_t=2$ forces $k_{t+1}=0$. Cut the window from left to right into tiles $(2,0)$, $(1)$, $(0)$ of values of $k$. In each tile the sum is at most the length. A request that starts with $k_t=2$ also uses round $t+1$, so tiles do not leave the window.

\emph{$M=8$, $S_Q$.} Two $(2,4)$ never overlap (last round of the older: at least $6+3$). $(5,1)$ needs $6$ and meets neither another $(5,1)$ nor a $(2,4)$.

\emph{$M=8$, $S_P$.} $2k_t+3k_{t-1}+4k_{t-2}\le8$, so $k_t\le2$. If $k_t=2$, then $k_{t+2}=0$ since $4\cdot2=8$, and $k_{t+1}=0$ since otherwise round $t+2$ has load at least $8+3$. If $k_t=1$, then $k_{t+1}\le1$, since $k_{t+1}=2$ gives load at least $4+6$ in round $t+2$; and if $k_{t+1}=1$ then $k_{t+2}=0$, since $4+3+2>8$. Cut the window from left to right into tiles $(2,0,0)$, $(1,1,0)$, $(1,0)$, $(0)$. In each tile $\frac32\cdot\text{sum}\le\text{length}$, and tiles stay in the window because each request lasts three rounds.

\emph{$M\ge9$, $S_Q$.} The last round of $V=(M{-}6,6)$ is full, so two $V$ never overlap, and no $(1,3)$ is active in the last round of a $V$. A $(1,3)$ contained in a single $V$ would have its third round in round $i\ge3$ of that $V$, with load $(M-6+i)+4>M$. So each $(1,3)$ is active in some round without $V$. At most $M/2$ requests are active in a round, so there are at least $2\#(1,3)/M$ rounds without $V$.

\emph{$M\ge9$, $S_P$.} $2(M-4)>M$, so two $(M{-}5,1)$ never meet, and $(M-4)+5>M$, so $(4,1)$ never meets $(M{-}5,1)$. At most $M/5$ requests $(4,1)$ run in one round.
\end{proof}

Give each request the weight of Lemma~\ref{lem:3} for the stream in question. Weights are assigned by origin (stream or burst), not by type: for $M=9$ and $S_P$, a stream request $(4,1)$ has weight $1$ and a burst request $(4,1)$ has weight $1/M$. Every weight is at most $6$.

\begin{lemma}[the burst hurts one type]\label{lem:4}
Let $\lambda=1/2$ for $M=6$, $\lambda=1/3$ for $M=7,8$, and $\lambda=1/(3M^2)$ for $M\ge9$. Release the burst at time $0$. For every schedule, at least one of the following holds for the burst requests not started before round $T$: the $P$'s have total weight at least $\lambda T-M$ (weights for $S_P$), or the $Q$'s have total weight at least $\lambda T-M$ (weights for $S_Q$).
\end{lemma}
\begin{proof}
Requests started before round $T$ fit in a window of $L=T+M$ rounds. Let $x$ and $y$ be the numbers of $P$ and $Q$ among them.

\emph{$M=6$.} $x+y\le L$. Charge a $P$ to its round, a single $Q=(1,2)$ to its second round and a pair of $Q$'s to its two rounds. A $P$ (load $4$) fits in none of the rounds charged by $Q$'s: second round of a $Q$, $4+3$; first round of a pair, $4+4$. The rounds charged by $Q$'s are distinct, since a pair has no $Q$ started in the round before or after it. So at least $2T-(T+6)$ requests are left, and one type has at least $T/2-3$.

\emph{$M=7$.} $x+y\le4L/3+2$. Use the tiles $(2,0)$, $(1)$, $(0)$ for $P=(1,2)$. A $Q$ in round $t$ requires $5+2k_t+3k_{t-1}\le7$, so $k_{t-1}=0$ and $k_t\le1$. Hence a tile $(2,0)$ contains no $Q$, a tile $(0)$ at most one, and a tile $(1)$ at most one. Only a tile $(1)$ with a $Q$ has a count exceeding its length, by $1$; call its round \emph{rich}. Let $t<t'$ be consecutive rich rounds. Since $k_t=1$ and $k_{t'-1}=0$, $t'\ge t+2$. If $t'=t+2$, round $t+1$ is a tile $(0)$ without $Q$ ($k_t=1$), and its deficit $1$ pays for $t$. Otherwise $t'\ge t+3$. So the unpaid excess is at most $L/3+2$. The number left is at least $2T-4(T+7)/3-2=2T/3-34/3$, and one type has at least $T/3-17/3$.

\emph{$M=8$.} $\frac32x+y\le4L/3$. Use the tiles $(2,0,0)$, $(1,1,0)$, $(1,0)$, $(0)$ for $P=(1,3)$. A $Q$ in round $t$ requires $6+2k_t+3k_{t-1}+4k_{t-2}\le8$, so $k_{t-1}=k_{t-2}=0$ and $k_t\le1$. So the tiles contain at most $0,1,1,1$ $Q$'s, and $\frac32(\text{sum})+(\text{$Q$'s})$ is at most $3,4,5/2,1$, never more than $4/3$ of the length. The total weight of the burst is $T+T$, so weight at least $2T/3-32/3$ is left, and one type has at least $T/3-16/3$.

\emph{$M\ge9$.} Call a round \emph{full} if it contains $m$ $P$'s, and let $d$ be the number of rounds of the window that are not full. Then $x\le mL-d$. In a full round at most $M-5m\le4$ units are free. Two $Q$'s that only use full rounds never overlap: in the last round of the older one they would need at least $4+2$. So there are at most $L/3$ such $Q$'s. Every other $Q$ is active in a non-full round, and there are at most $dM/2$ of these. So $y\le L/3+dM/2$. If $d\ge L/(3M)$, at least $mT-mL+d\ge T/(3M)-M^2/5$ $P$'s are left, of weight at least $T/(3M^2)-M/5$. If $d<L/(3M)$, then $y<L/2$ and at least $T/2-M/2$ $Q$'s are left, of weight at least $T/(2M)-1/2$.
\end{proof}

\subsection{Conclusion}

\begin{proposition}\label{prop:5}
Let $M\ge6$ and $\sqrt n\ge16M^2/\lambda$. Then $\Rdet(n,M)\ge\lambda\sqrt n/(1344M)$. For all $n$, $\Rdet(n,M)\ge\min\{\lambda/(1344M),\lambda/(16M^2)\}\sqrt n$.
\end{proposition}
\begin{proof}
Take $T$ a multiple of $3$ with $\sqrt n/M-3\le T\le\sqrt n/M$. Then $T\ge\sqrt n/(2M)$ and $\lambda T\ge8M$; in particular $T\ge M$. Release the burst at time $0$. By Lemma~\ref{lem:4} one type has unstarted weight at least $\lambda T-M$ at the beginning of round $T$. By causality the adversary knows which one; if both alternatives hold, it picks either. Let $T_0=T+M$. From $T_0$ on, release the stream that blocks this type, until exactly $n$ requests have been released.

\emph{The scheduler.} Let $t\ge T_0$ be a round of the stream phase. The stream weight released up to round $t$ is at least $t-T_0-5$. The requests of the blocked type and of the stream that start in rounds $T,\dots,t$ fit in a window of $t-T+M$ rounds, so by Lemma~\ref{lem:3} their weight is at most $t-T+M$. So the unstarted weight after the starts of round $t$ is at least
\[
(\lambda T-M)+(t-T-M-5)-(t-T+M)\ \ge\ \lambda T-4M\ \ge\ \lambda T/2 .
\]
Each weight is at most $6$, so at least $\lambda T/12$ requests are waiting. The stream has at least $n-MT\ge n-\sqrt n\ge n/2$ requests and releases at most one per round on average, so the phase lasts at least $n/2-6\ge n/4$ rounds. So $\TEL\ge n\lambda T/48$.

\emph{$\OPT$.} Run all burst requests of the blocked type in $[0,T_0)$ (Lemma~\ref{lem:1}), run every stream request on arrival, and let the other type ride (Lemma~\ref{lem:2}). If the stream ends earlier, continue with the same starts. Burst requests complete by $T_0+6MT+6\le8MT$, so together they cost at most $MT\cdot8MT\le8n$. Stream requests cost at most $6$ each. So $\OPT\le14n$.

The ratio is at least $\lambda T/672\ge\lambda\sqrt n/(1344M)$. For $\sqrt n<16M^2/\lambda$ use $\Rdet\ge1$.
\end{proof}

\section{Upper bound for every fixed $M$}

\subsection{Fluid makespan}

Let $G$ be the finite directed graph whose vertices are the multisets of requests that can be carried into a round (current memory and rounds left), such that running them out with no further starts is feasible. An edge is one round: a multiset of starts, then one step of progress, again such that running out is feasible. $\emptyset$ is the empty state. A schedule that begins and ends with empty memory is a closed walk at $\emptyset$, and its length is its number of rounds. Let $\mathcal C$ be the set of simple cycles of $G$ other than the idle loop at $\emptyset$. For $c\in\mathcal C$ let $|c|$ be its length and $a_c$ the vector of the numbers of starts of each type. For a vector $q\ge0$ of numbers of requests per type let
\[
f(q)=\min\Bigl\{\sum_c\lambda_c|c|:\ \sum_c\lambda_ca_c\ge q,\ \lambda\ge0\Bigr\}.
\]
By LP duality $f(q)=\max_{w\in W}w\cdot q$, where $W$ is the finite set of vertices of $\{w\ge0:\ w\cdot a_c\le|c|\ \forall c\in\mathcal C\}$. This polytope is bounded: repeating one type $j$ back to back gives $w_j\le o_j\le M-1$.

\begin{lemma}\label{lem:6}
(i) If requests $q$ fit in a window of $L$ rounds, then $w\cdot q\le L$ for all $w\in W$. (ii) $|q|\le(M/2)f(q)$. (iii) There is an optimal $\lambda$ with $\sum_c\lambda_ca_c=q$.
\end{lemma}
\begin{proof}
(i) A closed walk decomposes into simple cycles with the same total length and the same starts. (ii) Every request uses at least $2$ units in each round, so at most $M/2$ are active in a round and $|a_c|\le(M/2)|c|$. (iii) Suppose type $j$ is covered in excess. Split off a part $\mu\le\lambda_c$ of a cycle $c$ that starts $j$. Consider the periodic schedule that repeats $c$ forever, and delete the same start of $j$ in every period. The result is again periodic with period $|c|$, so it gives a closed walk of the same length with one start of $j$ less, which decomposes into simple cycles; idle loops are dropped. Choose $\mu$ so that the excess is removed or $\lambda_c$ is used up. The cost does not increase. Deleting starts strictly lowers the number of starts in a cycle, so the process ends.
\end{proof}

\paragraph{Constants.} $K=|\mathcal C|$; $\ell=\max|c|$; $\delta$ is the smallest positive value of $|c|-w\cdot a_c$ over $c\in\mathcal C$, $w\in W$ ($\delta=1$ if there is none; always $\delta\le\ell$);
\[
\varepsilon=\delta/(4\ell|W|)\le1/4,\qquad \eta=\min\{3/(4K\ell),\ \varepsilon/(4\ell)\}.
\]

\begin{lemma}[choice of the cycle]\label{lem:7}
Let $q\ne0$, $f=f(q)$, and $W_q=\{w\in W:\ w\cdot q\ge(1-\varepsilon)f\}$. Let $\lambda$ be an optimal solution that covers $q$ exactly. Then there is a cycle $c$ with $w\cdot a_c=|c|$ for all $w\in W_q$ and $\lambda_c\ge\eta f$.
\end{lemma}
\begin{proof}
For $w\in W_q$, $\sum_c\lambda_c(|c|-w\cdot a_c)=f-w\cdot q\le\varepsilon f$. So the cycles that are not tight for $w$ have total coefficient at most $\varepsilon f/\delta$. Cycles that are not tight for some $w\in W_q$ contribute at most $\ell|W|\varepsilon f/\delta=f/4$ to $\sum\lambda_c|c|=f$. The other cycles contribute at least $3f/4$, so one of them has $\lambda_c|c|\ge3f/(4K)$.
\end{proof}

\subsection{The policy}

The policy works in \emph{chunks}, defined below. A \emph{decision} is made whenever no chunk is running and requests are waiting. Let $q$ be the waiting requests and $f=f(q)$.
\begin{itemize}
\item If $\eta f<1$, run any single waiting request. This is a chunk; it ends when the request completes.
\item If $\eta f\ge1$, take $c$ from Lemma~\ref{lem:7} and run it $h=\lfloor\eta f\rfloor$ times. The requests exist, since $ha_c\le\lambda_ca_c\le q$.
\end{itemize}
The cycle $c$ may avoid the empty state. Then start at any state $\sigma$ of $c$, omit the requests that $\sigma$ already contains, and after $h$ passes let the active requests run out. The chunk ends after the $h$ passes and this run-out, and the memory is then empty. The memory may also be empty at some moments inside a chunk; no decision is made there. Omitting requests only lowers the load, and running out takes at most $M$ rounds. So the chunk starts exactly $ha_c$ requests and has length between $h|c|$ and $h|c|+M$. The policy is causal and does not use $n$.

\begin{lemma}\label{lem:8}
Let $Z=\sqrt{\OPT}$ for an instance with at least one request.\\
(a) $N_{\OPT}(t)\le\sqrt M\,Z$ for all $t$.\\
(b) The rounds in which the policy has an uncompleted request number at most $(M+1)\min\{\OPT,(M-1)n\}$.\\
(c) At every decision time $f(q)\le C_1Z$, where $C_1=\frac4{3\varepsilon}\bigl(2M^{3/2}+4M(M+1)/\eta\bigr)+2/\eta$.
\end{lemma}
\begin{proof}
(a) If $N$ requests are uncompleted at $t$, at most $M/2$ of them complete in each later round. The $k$-th one has flow time at least $2k/M$, so $\OPT\ge N^2/M$.

(b) The policy is inside a chunk whenever a request is uncompleted. For a cycle chunk and any $w\in W_q$, $h|c|=w\cdot(ha_c)$ is at most the sum of $o$ over the started requests, because $w_j\le o_j$. So a chunk has length at most $M+\sum o\le(M+1)\sum o$ over its requests. Summed over all chunks $\sum o\le\min\{\OPT,(M-1)n\}$.

(c) Let $t$ be a decision time at which $f(q(t))$ is maximal, $V=f(q(t))$ and $V=w\cdot q(t)$ with $w\in W$. If $V<2/\eta$ or $V<Z$ we are done. Otherwise consider the busy period of the policy that contains $t$ (a maximal sequence of back-to-back chunks).

\emph{Arrivals.} Let $s\le t$. The requests that arrive after $s$ and at most $t$ and that $\OPT$ completes by time $t$ fit in the $t-s$ rounds between. So by Lemma~\ref{lem:6}(i) all arrivals in $(s,t]$ have $w$-weight at most $t-s+(M-1)N_{\OPT}(t)$. The same bound holds for arrivals in $[s,t]$.

\emph{Case 1: some decision time $s<t$ of this busy period has $w\cdot q(s)<(1-\varepsilon)V$.} Take the last one. The chunk started at $s$ need not be tight for $w$. Its length is at most $\eta f(q(s))\ell+M\le\eta\ell V+M\le\varepsilon V/4+M$. At every later decision time $u<t$, $w\cdot q(u)\ge(1-\varepsilon)V\ge(1-\varepsilon)f(q(u))$. So $w$ is in $W_{q(u)}$, the chunk is tight for $w$, and since $f(q(u))\ge(1-\varepsilon)V\ge V/2\ge1/\eta$ it is a cycle chunk. It removes $w$-weight $h|c|$, at least its length minus $M$, and it has length at least $h\ge\eta f(q(u))/2\ge\eta V/4$. By (b) there are at most $4(M+1)Z^2/(\eta V)$ such chunks. So
\[
V=w\cdot q(t)\le(1-\varepsilon)V+(M-1)N_{\OPT}(t)+(\varepsilon V/4+M)+4M(M+1)Z^2/(\eta V).
\]

\emph{Case 2: there is no such $s$.} Let $s_0$ be the first decision time of the busy period. Everything waiting at $s_0$ arrived at $s_0$, and all chunks from $s_0$ to $t$ are tight for $w$. The same computation gives $V\le(M-1)N_{\OPT}(t)+4M(M+1)Z^2/(\eta V)$.

In both cases, with (a), $V\ge Z$ and $Z\ge1$, $(3\varepsilon/4)V\le M+(M-1)\sqrt M\,Z+4M(M+1)Z/\eta\le(2M^{3/2}+4M(M+1)/\eta)Z$.
\end{proof}

\begin{proposition}\label{prop:9}
For all $M\ge2$ and $n$, $\Rdet(n,M)\le M^2C_2\sqrt n$ with $C_2=MC_1+M^2+\sqrt M$.
\end{proposition}
\begin{proof}
Let $r$ be a round in a chunk started at time $u$, with $V=f(q(u))\le C_1Z$. The requests uncompleted at $r$ were waiting at $u$ or arrived in $(u,r]$. The first number at most $MV/2$ by Lemma~\ref{lem:6}(ii). Of the second, $\OPT$ completes at most $(M/2)(r-u)$ by time $r$, so they number at most $(M/2)(r-u)+N_{\OPT}(r)$. The chunk has length at most $\eta\ell V+M\le V+M$. So $N(r)\le MV+M^2/2+\sqrt M\,Z\le C_2Z$. By Lemma~\ref{lem:8}(b) at most $(M^2-1)n$ rounds have $N(r)>0$. So $\TEL\le M^2n\,C_2\sqrt{\OPT}$, and since $\OPT\ge n$, $\TEL/\OPT\le M^2C_2\,n/\sqrt{\OPT}\le M^2C_2\sqrt n$.
\end{proof}

Propositions~\ref{prop:5} and~\ref{prop:9} prove Theorem~\ref{thm:1}.

\section{Constant ratio for $M\le4$}

\paragraph{$M\le3$.} Two requests never overlap for $M=3$ (each uses at least $2$ units). Any policy that is never idle while a request waits has the least possible unfinished work $U(r)$ in every round. Since $1\le o\le2$, $N(r)\le U(r)\le U_{\OPT}(r)\le2N_{\OPT}(r)$, so the ratio is at most $2$. For $M=2$ all requests are $(1,1)$, and the policy is optimal.

\paragraph{$M=4$.} The types are $A=(1,1)[2]$, $B_2=(1,2)[2,3]$, $B_3=(1,3)[2,3,4]$, and $D$: $(2,1)[3]$, $(2,2)[3,4]$, $(3,1)[4]$. The only possible overlap is an $A$ in the first round of one $B$, or of one other $A$. So every schedule is a sequence of disjoint \emph{blocks}: $D$, $B$, $A{+}B$, $A{+}A$, $A$. A block starts all its requests together.

\paragraph{Policy.} When the memory is empty and requests wait, run the first possible block of this list: (1) a $D$; (2) a waiting $B$ of largest output length ($B_3$ before $B_2$), together with an $A$ if one waits; (3) two $A$'s; (4) one $A$. Define three weights:
\begin{center}
\begin{tabular}{@{}lcccc@{}}
\toprule
 & $A$ & $B_2$ & $B_3$ & $D$\\
\midrule
$w_1$ & $0$ & $2$ & $3$ & $o$\\
$w_2$ & $1/2$ & $3/2$ & $5/2$ & $o$\\
$y$ & $0$ & $0$ & $3$ & $o$\\
\bottomrule
\end{tabular}
\end{center}
A block has $w_1$-, $w_2$- and $y$-weight at most its length. So requests that fit in a window of $L$ rounds have weight at most $L$, for each of the three weights. For a decision time $t$ of the policy let $q(t)$ be its waiting requests, and let $p(t)$ be the requests that arrived by $t$ and that $\OPT$ has not completed at $t$.

\begin{lemma}\label{lem:10}
At every decision time $t$: $w_1\cdot q(t)\le w_1\cdot p(t)$, $y\cdot q(t)\le y\cdot p(t)+1$, $w_2\cdot q(t)\le w_2\cdot p(t)+3$.
\end{lemma}
\begin{proof}
\emph{$w_1$.} A block that contains a $B$ or $D$ has $w_1$-weight equal to its length. Let $s<t$ be the last round in which the policy is idle or runs a block of $A$'s only (lasting one round). No $B$ or $D$ waits at $s$. So $w_1\cdot q(t)$ is the $w_1$-weight of the arrivals in $(s,t]$ minus $(t-s-1)$. Those of them that $\OPT$ completes by $t$ fit in rounds $s+1,\dots,t-1$ and have weight at most $t-s-1$. The claim follows. If there is no such $s$, the same argument starts at time $0$.

\emph{$y$.} Blocks with a $D$ or $B_3$ have $y$-weight equal to their length. Let $s$ be the start of the last block before $t$ without $D$ or $B_3$, or the last idle round. No $D$ or $B_3$ waits at $s$, and the block has length at most $2$. So $y\cdot q(t)$ is the $y$-weight of the arrivals in $(s,t]$ minus at least $t-s-2$, while $\OPT$ completes at most $t-s-1$ of it.

\emph{$w_2$.} The blocks $D$, $A{+}B$ and $A{+}A$ have $w_2$-weight equal to their length. A single $B$ and a single $A$ have $w_2$-weight $1/2$ less than their length. Let $s$ be the start of the last such single block before $t$, or the last idle round if that is later.

If a single $B$ starts at $s$, then only $B$'s wait at $s$, because neither a $D$ nor an $A$ does. For $B_2$ and $B_3$ we have $w_2=\frac34w_1+\frac1{12}y$, and for every type $\frac34w_1+\frac1{12}y\le w_2$ (for $D$ it is $\frac56o$). So by the first two claims $w_2\cdot q(s)\le\frac34w_1\cdot p(s)+\frac1{12}(y\cdot p(s)+1)\le w_2\cdot p(s)+\frac1{12}$. If a single $A$ starts at $s$, it is the only waiting request and $w_2\cdot q(s)=1/2$. If $s$ is idle, $w_2\cdot q(s)=0$.

From $s$ to $t$ the policy removes $w_2$-weight at least $t-s-1$. The requests that $\OPT$ completes in $(s,t]$ fit in a window of $t-s+2$ rounds, because each lasts at most $3$ rounds. With $z$ the $w_2$-weight of the arrivals in $(s,t]$,
\[
w_2\cdot q(t)\le w_2\cdot q(s)+z-(t-s-\delta_s),\qquad w_2\cdot p(t)\ge w_2\cdot p(s)+z-(t-s+2),
\]
where $\delta_s=1/2$ if $s$ starts a block and $\delta_s=1$ if $s$ is idle. So $w_2\cdot q(t)-w_2\cdot p(t)\le w_2\cdot q(s)-w_2\cdot p(s)+2+\delta_s$, which is at most $\frac1{12}+\frac52$, $\frac12+\frac52$ or $0+3$ in the three cases. If there is no such $s$, the same computation from time $0$ gives at most $0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:2} for $M=4$]
All $w_2$-weights are between $1/2$ and $5/2$. So at a decision time $u$ the number of waiting requests is at most $2(w_2\cdot p(u)+3)\le5N_{\OPT}(u)+6$. Let $r$ be a round of the block started at $u$, so $r\le u+2$. $\OPT$ completes at most $4$ requests in rounds $u$ and $u+1$. So $N_{\OPT}(u)\le N_{\OPT}(r)+4$, and at most $N_{\OPT}(r)+4$ requests arrive in $(u,r]$. Hence $N(r)\le5(N_{\OPT}(r)+4)+6+N_{\OPT}(r)+4=6N_{\OPT}(r)+30$. A request is active in every round with $N(r)>0$, so there are at most $\sum o\le\OPT$ such rounds. Summing, $\TEL\le6\,\OPT+30\,\OPT=36\,\OPT$.
\end{proof}

\section{The case $M=5$}

For $M=5$ the ratio is $O(\sqrt n)$ by Theorem~\ref{thm:1}. Whether $\Rdet(n,5)$ is bounded is open. The construction of Section~2 uses two streams with opposite preferences and is given for $M\ge6$.

\section{Small $n$}\label{sec:sim}

The table gives lower bounds $\Rdet(n,M)\ge$ value, found by exhaustive search. The adversary releases exactly $n$ requests of any types in rounds $0,\dots,H$. In every round it chooses the released multiset, then the scheduler chooses its starts, knowing the whole past. After the last release the scheduler completes optimally. $\OPT$ is computed exactly for each release sequence. Each value is the exact value of this restricted game, computed with rational arithmetic; it is a lower bound for $\Rdet(n,M)$, since the restriction only limits the adversary.
\begin{center}
\begin{tabular}{@{}cccc@{}}
\toprule
$M$ & $n=2$ & $n=3$ & $n=4$\\
\midrule
$4$ & $\ge6/5$ ($H=9$) & $\ge9/7$ ($H=7$) & $\ge3/2$ ($H=5$)\\
$5$ & $\ge4/3$ ($H=8$) & $\ge3/2$ ($H=6$) & \\
$6$ & $\ge11/8$ ($H=9$) & $\ge16/9$ ($H=7$) & \\
$7$ & $\ge13/9$ ($H=12$) & & \\
$8$ & $\ge3/2$ ($H=12$) & & \\
$9$ & $\ge3/2$ ($H=13$) & & \\
$10$ & $\ge20/13$ ($H=14$) & & \\
$12$ & $\ge25/16$ ($H=15$) & & \\
\bottomrule
\end{tabular}
\end{center}
Scripts for the finite checks (the workload inequalities of Section~2 for windows up to $40$ rounds, the riding patterns, the explicit $\OPT$ schedules of Section~2.3, the $M=4$ policy against the exact optimum on random instances, and the table above) are in the repository \url{https://github.com/ssenge/LAIF} under \texttt{laif/online-kv-cache-fixed-memory}.

The author chose the problems and is responsible for the content.

\end{document}